\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=0.92in,vmargin=0.78in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\folio}[2]{\href{https://tile.loc.gov/storage-services/service/rbc/rbc0001/2010/2010rosen1335/2010rosen1335.pdf\#page=#1}{f.~#2}}
\title[Galileo's geometric and military calculator manual]{A Mathematical Flaw in Galileo's 421-Year-Old\\Geometric and Military Calculator Manual}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{1 January 2027}
\thanks{DOI \href{https://doi.org/10.5281/zenodo.25753843}{10.5281/zenodo.25753843}}
\edef\archivefile{\detokenize{A_Mathematical_Flaw_in_Galileos_421-Year-Old_Geometric_and_Military_Calculator_Manual.zip}}
\IfFileExists{\archivefile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archivefile} >>} file {\archivefile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\archivefile) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\archivefile) \effile\space 0 R] >> }}{}
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\pdftrailerid{}
\begin{document}
\begin{abstract}
In 1606, Galileo Galilei published instructions for arranging soldiers into rectangular formations using his geometric and military compass. We test his procedure by asking whether the compass settings alone determine the exact dimensions whenever an integer solution exists. We show that this procedure is provably flawed. We demonstrate that his prescribed rounding algorithm can make two armies of different sizes mathematically indistinguishable. At a ratio of $2:1$, both $578$ and $648$ soldiers give identical settings. Rounding the two sides separately fails in $319$ of $626$ cases in a finite enumeration and has no uniform threshold for success over all unequal ratios. Rounding one common unit instead recovers every exact nonsquare formation above $1250$ soldiers when halfway counts round down. This bound is sharp. We also identify a conflict between two surveying instructions that can change a depth estimate by a factor of $400$. The mathematical results are verified in Lean~4.
\end{abstract}
\maketitle

\section{Galileo's military compass of 1606}

Galileo's compass was a calculating instrument with two hinged arms engraved with scales \cite{Museo}. Opening the arms changed the distances between corresponding marks. A reader could use a pair of dividers to transfer these distances from one scale to another and so perform a calculation.

Galileo's \emph{Le operazioni del compasso geometrico et militare} (\emph{Operations of the Geometric and Military Compass}) \cite{Gal} is his 1606 manual for the instrument. In Operation XIII he arranges $4335$ soldiers at a front-to-flank ratio of $5:3$. His answer, $85$ by $51$, is exact. Yet he sets the compass using only $43$ for the headcount. How much can the reader recover from that setting?

\section{Two armies, one instrument setting}

Write $m$ for the number of hundreds. Galileo adds one when the discarded digits exceed $50$. We therefore take
\begin{equation}\label{mark}
 m_0(N)=\left\lfloor\frac{N+49}{100}\right\rfloor .
\end{equation}
We also consider any rule with $|100m-N|\le50$, leaving ties open. Appendix~B explains the textual basis for this choice and the restriction to unequal sides.

For a reduced ratio $a:b$ with $a,b$ positive and unequal, put $c=ab\ge2$. An exact rectangle exists precisely when
\begin{equation}\label{shape}
 N=ck^2,\qquad (x,y)=(ak,bk),\qquad k\in\mathbb Z_{>0}.
\end{equation}
Indeed $ay=bx$ implies $a\mid x$ by coprimality. Writing $x=ak$ gives $y=bk$.

\newpage
At a fixed opening, transverse length at geometric mark $s$ is proportional to $\sqrt{s}$. Galileo fits $10a$ at $c$ and reads at $m$, then repeats with $10b$. The ideal readings are
\begin{equation}\label{scale}
 (X,Y)=(az,bz),\qquad z=\sqrt{100m/c}.
\end{equation}
Rescaling both terms of the ratio leaves the readings unchanged. Thus we may set $4:2$ for $2:1$, fitting lengths $40$ and $20$ at mark $8$. The decisive step has already occurred before either length is read.
\begin{center}
\begin{tabular}{@{}rccc@{}}
\toprule
Soldiers & Exact formation & Mark $m$ & Ideal readings $(X,Y)$\\
\midrule
$578$ & $34\times17$ & 6 & $(20\sqrt3,10\sqrt3)$\\
$648$ & $36\times18$ & 6 & $(20\sqrt3,10\sqrt3)$\\
\bottomrule
\end{tabular}
\end{center}
The two armies differ by $70$ soldiers. Even a perfect instrument gives the same lengths. Any rule using only the ratio and those lengths must give the same answer for both. Call two distinct counts \emph{ambiguous} if they admit exact rectangles at the same ratio and give the same mark. Order pairs by their larger count.

\section{The sharp threshold for exact recovery}
\begin{theorem}\label{sharp}
Fix any nearest-hundred rule. Over all unequal ratios, the only ambiguous pairs with larger count at least $648$ are $(578,648)$ and, if $m(1250)=12$, $(1152,1250)$. Both occur at $2:1$ up to reversal.

For $N=ck^2\ge648$, rounding $z$ to the nearest integer recovers $k$ except at the larger member of each such pair at its indicated ratio. There it returns $k-1$. Consequently the sharp uniform cutoff is $1250$ for ties down or to even and $648$ for ties up.
\end{theorem}

\begin{proof}
Start at $N\ge548$ so that a second count sharing the mark of a count at least $648$ is included. If $c(4k-1)>200$, then
\[
 c(2k-1)^2<4N-200\le400m\le4N+200<c(2k+1)^2.
\]
Thus $k-\tfrac12<z<k+\tfrac12$. Otherwise $3ck\le c(4k-1)\le200$, so $ck\le66$. Since $548\le(ck)k$, we have $k\ge9$, hence $c\le5$ from $c(4k-1)\le200$. Now $4ck\le205$ gives $ck\le51$, so $k\ge11$ and $c\le4$.

The table lists every remaining possibility. Entries proceed in order of increasing $k$. A slash gives the two choices at $1250$.
\begin{center}
\small
\begin{tabular}{@{}ccll@{}}
\toprule
$c$ & $k$ & $m$ & Nearest integer to $z$\\
\midrule
$2$ & $17,\ldots,25$ & $6,6,7,8,9,10,11,12,12/13$ & $17,17,19,20,21,22,23,24,24/25$\\
$3$ & $14,15,16$ & $6,7,8$ & $14,15,16$\\
$4$ & $12$ & $6$ & $12$\\
\bottomrule
\end{tabular}
\end{center}
Each entry follows by comparing $400m$ with $c(2j\pm1)^2$ for the proposed result $j$. For instance, at $1250$ the squared midpoint test gives $4\cdot1200=4800<2\cdot49^2=4802$ for mark $12$, whereas $2\cdot49^2<4\cdot1300<2\cdot51^2$ for mark $13$.

If $ck^2<c\ell^2$ share a mark, both give the same rounded unit. Each index either stays fixed or decreases by one. Hence the larger index must decrease and the smaller must equal $\ell-1$. The table forces $c=2$ and $\ell=18$ or $25$, with $25$ possible only at mark $12$. Both pairs occur as stated. This also proves uniqueness at $648$.
\end{proof}

If both competing counts are known in advance to exceed $1152$, uniqueness already follows. This extra information excludes the smaller member of the last pair. The recovery rule itself only uses $m$ and the reduced ratio.

\newpage
\section{Why independent rounding fails}
Consider rounding $X$ and $Y$ independently to the nearest integer. This is one natural interpretation of a scale reading in whole soldiers. Galileo makes no explicit guarantee of exact integer recovery. The table uses \eqref{mark}.
\begin{center}
\begin{tabular}{@{}rccrcc@{}}
\toprule
$N$ & Ratio & Exact sides & $m_0$ & Separate rounding & Rounded unit\\
\midrule
$578$ & $2:1$ & $34\times17$ & 6 & $35\times17$ & 17\\
$648$ & $2:1$ & $36\times18$ & 6 & $35\times17$ & 17\\
$1152$ & $2:1$ & $48\times24$ & 12 & $49\times24$ & 24\\
$1250$ & $2:1$ & $50\times25$ & 12 & $49\times24$ & 24\\
$1352$ & $2:1$ & $52\times26$ & 14 & $53\times26$ & 26\\
$4046$ & $7:2$ & $119\times34$ & 40 & $118\times34$ & 17\\
$4335$ & $5:3$ & $85\times51$ & 43 & $85\times51$ & 17\\
\bottomrule
\end{tabular}
\end{center}
For $4046$, the squared readings are $14\,000$ and $8000/7$. The front rounds to $118$, a full soldier short.

\begin{proposition}\label{separate}
There is no finite threshold above which separate rounding always succeeds over all unequal ratios, even away from halfway cases.
\end{proposition}
\begin{proof}
Take $a=100t+49$ for any integer $t\ge13$, with $b=k=1$. Then $N=a$, $m=t$, and $z^2=1-49/a$, so $z$ rounds to $1$. But
\[
 (a-25.5)^2 < X^2=a(a-49)<(a-24.5)^2 .
\]
The first inequality follows from $2a>25.5^2$ and the second from $24.5^2>0$. Thus the rounded front is always $25$ short.
\end{proof}

The family lets the ratio grow beyond the physical scale. The persistent discrepancy comes from multiplying a small error in $z$ by a growing factor $a$. It does not require a large error in the unit itself.

\subsection*{How often does the order matter?}
Take each coprime $a>b\ge1$ with $ab\le50$ and each $k$ with $1250<abk^2\le5050$. Separate rounding misses at least one side in \textbf{319 of 626} triples. Restricting also to $a,b\le9$ gives \textbf{94 of 260}. These are counts of mathematical cases, with no weighting by historical use. The common-unit rule of Theorem~\ref{sharp} recovers all $626$.

\section{A correction using a single compass setting}

Use the reduced ratio. Fit length $10$ at geometric mark $c$ and read the interval at $m$. By \eqref{scale} this gives $z$. Galileo explains that the hinge prevents marking the arithmetic scale below $15$ \cite[Operation IV]{Gal}. Where the lengths permit, fit $20$ instead, read $2z$ and halve before rounding. Round $z$ once to $j$, then take $aj$ and $bj$ as the sides.

For $4046$ soldiers the unit rounds to $17$. The sides are $7\cdot17=119$ and $2\cdot17=34$. The correction needs only one geometric setting. If the original headcount is available, \eqref{shape} gives a direct check even below the threshold. The correction is a modern reconstruction. Galileo himself offers a shortcut for obtaining the flank from the front, which still leaves identical settings indistinguishable.

\newpage
\appendix
\section{A factor-of-400 discrepancy in Galileo's surveying instructions}

The formation problem asks what survives the loss of two digits. A second problem in the same manual turns on the meaning of the number passed from one instruction to the next. On \folio{59}{24r}, Galileo tells the reader to divide $10\,000$ by the mark when the plumb line cuts the hundred divisions next to the sighting edge, then to continue as written. He says the following examples will assume the opposite half.

On \folio{65}{27r}, with the pivot toward the eye $E$, the sight passes through the rim $B$ to the far bottom corner $C$. Galileo takes the observed mark $5$ and divides $100$ by it. His local rule gives the correct depth of twenty widths.
\begin{center}
\begin{minipage}{.32\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(121,140)
\put(51,12){\framebox(48,96){}}
\put(51,108){\makebox(-13,-9){$B$}}
\put(106,108){\makebox(0,0){$A$}}
\put(106,12){\makebox(0,0){$C$}}
\put(44,12){\makebox(0,0){$D$}}
\put(75,116){\makebox(0,0){$W$}}
\put(108,60){\makebox(0,0){$H$}}
\put(39,132){\line(-2,-1){29}}
\put(48,133){\makebox(0,0){$E$}}
\put(52,121){\makebox(0,0){$F$}}
\color{inkblue}
\linethickness{.9pt}
\put(39,132){\line(1,-2){60}}
\put(39,132){\vector(0,-1){62}}
\put(21,123){\qbezier(0,0)(9,-18)(27,-9)}
\put(22,61){\makebox(0,0){\scriptsize plumb}}
\end{picture}
\end{minipage}
\begin{minipage}{.61\linewidth}
\small
\textsc{Figure 1.} A section of the well redrawn for $H=2W$. The sight makes a smaller angle with the vertical than with the horizontal. The thread therefore lies in the half next to the sighting edge. The figure indicates which half to read. The printed number $5$ is a separate example.
\par\medskip
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Procedure at $n=5$ & Depth in widths\\
\midrule
Local instruction & $100/5=20$\\
Conversion first & $100/2000=1/20$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
Let $W=BA>0$ and $H=BD>0$. The quadrant projects two divided sides of a square radially onto an arc \cite[pp.~69--70]{Bern}. With horizontal and downward coordinates, the sight $(W,H)$ and its perpendicular $(-H,W)$ form equal-length axes. The vertical thread has positive coordinates $(u,v)$ on these axes, so $uW=vH$. Normalize the ray by $\max(u,v)=100$. The other coordinate is the mark $n$.

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Half & Raw mark $n$ & Converted mark $q$ & Correct depth\\
\midrule
Adjacent, $H\ge W$ & $100W/H$ & $10\,000/n$ & $100W/n$\\
Opposite, $H<W$ & $100H/W$ & $n$ & $Wn/100$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}\label{well}
Using the converted mark in the local division gives $D=W^2/H$. Thus $H/D=(H/W)^2$, with agreement only for $H=W$. The uniform rule after conversion is $H=Wq/100$.
\end{proposition}
\begin{proof}
Both rows give $q=100H/W$. Substitute in $D=100W/q$.
\end{proof}

The factor is $400$ in the example and is unbounded in the continuous model. Compare the river on \folio{67}{28r}. A width twenty times the bank height puts mark $5$ on the opposite half, exactly as the general convention assumes. The well uses the same number on the adjacent half. A reader who lets the local directions override the earlier rule gets the correct depth. The conflict arises only on literal composition.

\newpage
\linespread{1}\selectfont
\section{Original Italian passages and historical interpretation}

\subsection*{The formation}
Operation XII (\folio{29}{9r} to \folio{31}{10r}) varies its square-root method with the input. Around $100$, $5000$ and $50\,000$, Galileo discards respectively zero, two and three digits. These approximate ranges leave intermediate counts open to interpretation. Operation XIII refers square formations back to square roots. For unequal sides, \folio{30}{10v} extends the procedure for $4335$ to \emph{ogni altra moltitudine di soldati} (every other body of soldiers) and other ratios. It repeats the correction when the discarded digits \emph{passassero 50} (exceed $50$). We test this two-digit prescription wherever it is used.

Galileo offers a practical estimate without explicitly guaranteeing exact recovery. Capra's related example \cite{Cap} gives $117$ and $73$ for $8516$ at $8:5$. Their product is $8541$, and $40\nmid8516$ precludes exact sides. Heilbron \cite{Hei} discusses the reduction of $4335$ to $4300$. Our counterexamples deliberately admit exact solutions.

\subsection*{The well}
On \folio{59}{24r}, Galileo mentions \emph{in molte delle operazioni seguenti} (in many subsequent operations) and writes \emph{ne gl'essempi seguenti supporremo sempre} (in the following examples we shall always assume). Yet on \folio{65}{27r} he asks \emph{quante volte questo numero 5 entra in 100} (how many times this number $5$ goes into $100$). We normalize letter forms and punctuation. A reader might restrict the conversion to heights or treat the changed setup as a fresh start.

Capra \cite{Cap} distinguishes the two halves. Galileo's \emph{Difesa} \cite{Def} connects this treatment to Magini. Guidone \cite[Fig.~5]{Guid} derives $n/100=W/H$. We found no explicit comparison of the two instructions or statement of the sharp bounds in the passages examined.

\section{Computational and Lean verification}
The \href{https://doi.org/10.5281/zenodo.25753843}{Zenodo archive} includes \texttt{Galileo.lean}, which verifies Theorem~\ref{sharp} for all tie choices, Propositions~\ref{separate} and~\ref{well}, the examples and the finite counts. A nonnegative reading with square $p/q$ rounds strictly to $j\ge1$ if
\[
 q(2j-1)^2<4p<q(2j+1)^2,\qquad q>0 .
\]
Since $b(b+1)\le50$ and $2k^2\le5050$, we take $b\le6$, $k\le50$ and $b<a\le\lfloor50/b\rfloor$, filtering by coprimality and count. Every failure is strict. The archive includes the Lean~4.28.0 axiom audit and an independent Python check. The scale laws and historical interpretations are assumptions.
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}